\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp p-variation of Davenport series and a compensated divisor boundary},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\fp}{\operatorname{FP}}
\newcommand{\ee}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\calE}{\mathcal E}
\newcommand{\calI}{\mathcal I}
\newcommand{\calD}{\mathcal D}
\DeclareMathOperator{\lcm}{lcm}

\allowdisplaybreaks[2]
\title[Sharp variation of Davenport series]{Sharp \(p\)-variation of Davenport series\\
and a compensated divisor boundary}
\subjclass[2020]{Primary 26A45, 42A16. Secondary 11A25, 11M41}
\keywords{Davenport series, strong \(p\)-variation, rational jumps, divisor function, finite parts}
\author{Rui Hao}
\dedicatory{\upshape This is the third paper in the series \emph{Complex Geometry of Integers}.\\Residues at integer points on the real axis encode counts of ordered factorizations.}
\date{}
\begin{document}
\begin{abstract}
We prove a strong \(p\)-variation estimate for dyadic blocks of dilated
sawtooth functions. For \(1\le p<2\) the bound is \(Q^{2/p-1}\) times
the square root of a greatest common divisor sum over the coefficients
at frequencies \(Q\le n<2Q\). This sum controls both the mean square of
translated increments and the jumps on the finest rational scale.
For coefficients \(a_n n^{-s}\) with \(s>1\) and
\(a_n=O_\eta(n^\eta)\) for every \(\eta>0\), the series has finite
\(p\)-variation on every bounded interval when \(ps>2\).
For \(a_n=1\) and for divisor weights the condition is sharp on every
interval of positive length. A reciprocal change of variables gives
the same criterion for a matrix of compensated divisor sums, including
intervals containing the origin and the finite part at \(s=2\).
\end{abstract}
\maketitle

\section{Introduction and main results}

Let \(\{t\}=t-\lfloor t\rfloor\) and put
\[
  \psi(t)=\tfrac12-\{t\},\qquad
  W_s(a;x)=\sum_{n\ge1}a_n n^{-s}\psi(nx).
\]
The right value \(\psi(m)=1/2\) at \(m\in\Z\) fixes the contribution
of a jump at an endpoint. We allow coefficients in a fixed finite-dimensional
real or complex normed space and assume that
\begin{equation}\label{eq:sub}
   \norm{a_n}\le C_\eta n^\eta\qquad(\eta>0,\ n\ge1).
\end{equation}
For real \(s>1\) the series converges absolutely and uniformly. Its
sum is right-continuous with left limits. At a reduced fraction \(r/d\),
\(d\ge1\), the jump equals
\begin{equation}\label{eq:jumps}
 J_d=W_s(a;r/d)-W_s(a;(r/d)-)
     = d^{-s}\sum_{k\ge1} k^{-s}a_{kd}.
\end{equation}
Indeed, the summands with \(d\mid n\) have unit sawtooth jumps there.
At irrational points every summand is continuous.

For \(1\le p<\infty\) we use the strong variation seminorm
\[
 V_p(f;I)=\sup_{t_0<\cdots<t_m,\ t_i\in I}
       \left(\sum_{i=1}^m \norm{f(t_i)-f(t_{i-1})}^p\right)^{1/p}.
\]
The supremum ranges over all finite partitions inside the interval \(I\).
We write \(\tau(n)\) for the number of positive divisors of \(n\) and set
\[
 \beta(n)=
 \begin{cases}\tau(|n|)-2,& |n|\ge2,\\ 0,& |n|\le1.\end{cases}
\]
Thus \(\beta(n)\) counts the ordered decompositions of \(|n|\) into
two factors at least two.

\begin{theorem}\label{th:main}
Let \(s>1\), \(1\le p<\infty\), and let \(I\) be a bounded interval of
positive length. Under \eqref{eq:sub}, if \(ps>2\), the partial sums of
\(W_s(a;\cdot)\) converge in \(V_p(\cdot;I)\). If in addition
\begin{equation}\label{eq:noncancel}
       \norm{J_d}\ge c d^{-s}\qquad(d\ge d_0)
\end{equation}
for some \(c>0\), then
\[
 V_p(W_s(a;\cdot);I)<\infty\quad\Longleftrightarrow\quad ps>2 .
\]
This equivalence holds for real coefficients bounded below by a positive
constant and satisfying \eqref{eq:sub}, and for \(a_n=\beta(n)\).
In particular it holds for \(a_n=1\) and \(a_n=\tau(n)\).
\end{theorem}

For \(a_n=1\), formula \eqref{eq:jumps} gives \(\zeta(s)d^{-s}\).
The jumps alone force divergence at \(ps=2\). On the upper-bound
side, summing the seminorms of the individual sawtooths gives only
\(s>1+1/p\) for this example. The range \(2/p<s\le 1+1/p\) for
\(1<p<2\) calls for an estimate on groups of frequencies.

For a dyadic integer \(Q=2^j\), \(j\ge0\), put
\(\calI_Q=[Q,2Q)\cap\N\). For arbitrary coefficients \(b_n\) on this
block define
\[
 B_Q(x)=\sum_{n\in\calI_Q}b_n\psi(nx),\qquad
 \calE_Q(b)^2=\sum_{m,n\in\calI_Q}\gcd(m,n)\norm{b_m}\norm{b_n}.
\]

\begin{theorem}\label{th:block}
For every unit interval \(I\) and \(1\le p<2\),
\begin{equation}\label{eq:block}
 V_p(B_Q;I)\le C_p Q^{2/p-1}\calE_Q(b)
 \le C'_p Q^{2/p}\sqrt{\log(2Q)}\max_{n\in\calI_Q}\norm{b_n}.
\end{equation}
The constants may depend on the ambient normed space.
\end{theorem}

The proof uses a common translation of a nested family of dyadic grids.
A mean-square bound controls the increments down to mesh \(1/(8Q^2)\).
Below this mesh, each cell contains at most one jump. The arithmetic
quantity \(\calE_Q\) bounds both contributions. Section~\ref{sec:boundary}
constructs a matrix-valued primitive from dilations of integer divisor
weights. Section~\ref{sec:recip} expresses it in terms of two Davenport
series and proves the exact local criterion, including at the accumulation
point of the reciprocal periods.

\subsection*{Related work}
Jaffard \cite{J} studied the regularity of Davenport expansions.
Durand and Jaffard \cite[\S\S 3--4, 9]{DJ} develop the Fourier and jump
operators for these expansions. Their equation (36) treats the
compensation of the jumps at integers in a Hecke series.
For the multifractal analysis of pure jump series see Jaffard, Liao
and Zhang \cite{JLZ}. Their work on L\'evy functions \cite{JLZLevy}
treats a lacunary family of Davenport series. The sign and the values at integers in sawtooth conventions
vary across these works. Our proofs use the right-continuous convention
throughout. The elementary lower bound by the sum of powers of jumps
is part of the general theory of regulated functions
\cite[\S 2]{MN}. Theorem~\ref{th:block} controls the supremum over
partitions for a full dyadic frequency block. It allows complex
coefficients and imposes no spacing condition on their support.

\section{A bound for one block}\label{sec:block}

We first work with scalar coefficients. The identity
\(\sum_{d\mid k}\varphi(d)=k\), where \(\varphi\) is Euler's totient,
gives
\begin{equation}\label{eq:energy}
 \calE_Q(b)^2=\sum_{d<2Q}\varphi(d)
       \left(\sum_{\substack{n\in\calI_Q\\d\mid n}}|b_n|\right)^2 .
\end{equation}
In particular, writing \(A=\max_{n\in\calI_Q}|b_n|\), we obtain
\[
 \calE_Q(b)^2\le 4Q^2 A^2\sum_{d<2Q}\frac{\varphi(d)}{d^2}
       \ll Q^2 A^2\log(2Q).
\]

\begin{lemma}\label{lem:increment}
For \(0<h\le1\),
\[
 \int_0^1 |B_Q(x+h)-B_Q(x)|^2\dd x\ll h\,\calE_Q(b)^2.
\]
\end{lemma}
\begin{proof}
The Fourier coefficients at nonzero integers \(k\) are
\[
 \widehat B_Q(k)=\frac{1}{2\pi i k}
             \sum_{\substack{n\in\calI_Q\\n\mid k}}n b_n.
\]
This follows by integrating \(\psi\) on a period and applying the dilation
\(x\mapsto nx\). Parseval's identity bounds the integral by a constant times
\[
 \sum_{m,n\in\calI_Q} mn |b_m b_n|
       \sum_{\substack{k\ge1\\\lcm(m,n)\mid k}}
                      k^{-2}\min(1,k^2h^2).
\]
With \(L=\lcm(m,n)\), the inner sum is
\(L^{-2}\sum_{\ell\ge1}\min(\ell^{-2},L^2h^2)\ll h/L\).
For \(Lh\le1\) split at \((Lh)^{-1}\), and for \(Lh>1\) sum
\(\ell^{-2}\). The identity \(mn/L=\gcd(m,n)\) finishes the proof.
\end{proof}

\begin{lemma}\label{lem:fine}
Set \(h_0=1/(8Q^2)\). For any translated grid of mesh \(h_0\) and
closed unit interval \(I\), let \(\mathcal C\) consist of the closed
cells meeting \(I\). Then
\[
 \left(\sum_{C\in\mathcal C} V_1(B_Q;C)^p\right)^{1/p}
       \ll Q^{2/p-1}\calE_Q(b) \qquad (1\le p\le2).
\]
\end{lemma}
\begin{proof}
Distinct reduced fractions of denominators below \(2Q\) differ by at
least \(1/(4Q^2)\). A cell \([u,v]\) contributes the slope bound
\(h_0\sum n|b_n|\) and at most one jump in \((u,v]\).
The sum of squared jump magnitudes in a half-open period is bounded
by \eqref{eq:energy}, since a denominator \(d\) occurs \(\varphi(d)\)
times. Three periods suffice for all the cells. They number \(O(Q^2)\),
and \(\sum n|b_n|\le 2Q\calE_Q(b)\) by the \(d=1\) term in
\eqref{eq:energy}. The \(\ell^2\) norm of their total variations is
therefore \(O(\calE_Q(b))\). The finite-dimensional comparison of
\(\ell^p\) and \(\ell^2\) gives the claimed factor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:block}]
We may take \(I\) closed. For \(h=1,1/2,\ldots,h_0\), use the grids
\(\alpha+h\Z\) with the same \(\alpha\in[0,1]\). Let
\[
 L_h(\alpha)^p=\sum_{\substack{t\in\alpha+h\Z\\ [t,t+h]\subset I}}
                          |B_Q(t+h)-B_Q(t)|^p .
\]
Integration over \(\alpha\) counts each permissible left endpoint
with density \(1/h\), since \(1/h\) is integral. Thus
\begin{align}
 \int_0^1 L_h(\alpha)\dd\alpha
 &\le\left(h^{-1}\int_I |B_Q(t+h)-B_Q(t)|^p\dd t\right)^{1/p}\notag\\
 &\ll h^{1/2-1/p}\calE_Q(b) .\label{eq:average}
\end{align}
Here we used periodicity, \(p\le2\), and Lemma~\ref{lem:increment}.

Fix \(\alpha\) and a partition. In each partition interval take all
maximal grid cells contained in it, stopping at mesh \(h_0\).
At each scale at most two maximal cells occur in that interval.
Indeed, a maximal cell below the top scale has a parent extending past
one of the two ends. At most two residual pieces remain, each in a
finest cell. When there is no complete finest cell, splitting at the
possible interior grid point gives the same description.

Telescope the increments over these pieces and apply Minkowski's
inequality to the vector indexed by partition intervals.
At each scale the two groups of complete cells contribute at most
\(2L_h(\alpha)\). In one finest cell the sum of absolute increments of
all residual pieces is at most the total variation on the cell, since
their interiors are disjoint. Separating the first and second residual
pieces gives, uniformly over partitions,
\[
 V_p(B_Q;I)\le 2\sum_h L_h(\alpha)
        +2\left(\sum_{C\in\mathcal C}V_1(B_Q;C)^p\right)^{1/p}.
\]
Now average this inequality. For \(p<2\) the sum in
\eqref{eq:average} is geometric and bounded by a constant times
\(h_0^{1/2-1/p}\calE_Q(b)\). Lemma~\ref{lem:fine} gives the same order.
For a fixed finite-dimensional space, apply the scalar result in a basis
and use norm equivalence. This proves \eqref{eq:block}.
\end{proof}

\section{Summation and sharpness}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For \(1\le p<2\), \eqref{eq:block} with \(b_n=a_n n^{-s}\) gives
\begin{equation}\label{eq:dyadic}
 V_p(B_Q;I)\ll_{p,s,\delta,I,a} Q^{2/p-s+\delta}\qquad(\delta>0).
\end{equation}
Use \(\eta=\delta/2\) in \eqref{eq:sub} and absorb the logarithm.
To pass from unit to bounded intervals, split at finitely many endpoints
and use subadditivity under concatenation, which follows by writing
each crossing increment as a sum and applying Minkowski's inequality.
The same bound holds for every subblock by setting the remaining
coefficients equal to zero. For \(ps>2\) choose \(\delta<s-2/p\).
The resulting geometric series bounds every tail, first on each finite
partition by uniform convergence, then after taking the supremum.
For \(p\ge2\) choose \(2/s<p'<2\) with \(p'\ge1\) and use
\(V_p\le V_{p'}\).

For any finite set of interior jumps, choose disjoint short intervals
ending at them and let the left endpoints approach the jumps. This
bounds the sum of their \(p\)-th powers by \(V_p^p\). Choose a nonempty
open subinterval \(I_0\subset I\). For \(t=ps>1\), grouping nonnegative
terms by reduction of fractions gives
\begin{equation}\label{eq:count}
 \zeta(t)\sum_{\substack{r/d\in I_0\\(r,d)=1,\ d>0}}d^{-t}
   =\sum_{q\ge1}q^{-t}\#\{m\in\Z:m/q\in I_0\}.
\end{equation}
The count is \(q|I_0|+O(1)\), so the right side diverges for \(t\le2\).
Removing finitely many denominators leaves this conclusion unchanged.
Equation \eqref{eq:noncancel} now yields divergence, including equality.

The elementary estimate \(\tau(n)\ll_\eta n^\eta\) follows by bounding
\(j+1\le 2^j\le \ell^{j\eta}\) for all sufficiently large primes \(\ell\)
and absorbing \(\sup_{j\ge0}(j+1)\ell^{-j\eta}\) for the finitely many
others. For \(a_n\ge c>0\), use \(k=1\) in \eqref{eq:jumps}.
For \(\beta(n)\), use \(\beta(4d)\ge1\) and \(k=4\).
\end{proof}

The power of \(Q\) in the second bound of \eqref{eq:block} is optimal.
Take \(b_n=1\) throughout the block. Every reduced denominator
\(Q\le d<2Q\) gives a unit jump. Their number in \((0,1)\) is
\(\gg Q^2\) for \(Q\ge2\). Indeed, counting coprime pairs by
M\"obius inversion gives
\(\sum_{d\le X}\varphi(d)=X^2/(2\zeta(2))+O(X\log(2X))\)
by summing \(\sum_{k\le X}\mu(k)\lfloor X/k\rfloor^2\) over the
square and using symmetry. This yields \(V_p(B_Q;[0,1])\gg Q^{2/p}\).
Condition \eqref{eq:sub} alone permits much smaller variation.
For example \(a_n=\one_{\{n=2^j,\ j\ge0\}}\) gives finite total
variation for every \(s>1\) by summing \(O(2^{j(1-s)})\).

\section{A compensated divisor boundary}\label{sec:boundary}

Fix \(M=840\), and let \(E_{12}\) denote the matrix unit. Define
\[
 A(z)=\frac{\pi}{M}\cot\frac{\pi(z-1)}{M},\qquad
 B(z)=\sum_{n\ge2}\beta(n)\left(\frac1{z-n}+\frac1{z+n}\right).
\]
Pairing opposite poles gives locally uniform convergence away from the
integers by \eqref{eq:sub} for \(\beta\). The meromorphic matrix
\[
 K(z)=\begin{pmatrix}
 0&A(z)&0\\
 0&-B(z-4)&B(z)\\
 0&0&-B(z-4)-B(z+4)
 \end{pmatrix}
\]
defines a system \(Y'=K(z)Y/(2\pi i)\). The residues of \(K(z+4)\) at
\(n\in\Z\) are
\begin{equation}\label{eq:R}
 C_n=\begin{pmatrix}
 0&\one_{n+4\equiv1\pmod M}&0\\
 0&-\beta(n)&\beta(n+4)\\
 0&0&-\beta(n)-\beta(n+8)
 \end{pmatrix}.
\end{equation}
The pullback coefficient \(qK(qz+4)\) has residue \(C_n\) at \(n/q\).
For \(s>2\) the resulting weighted residues define a locally finite
matrix measure
\[
 \nu_s=\sum_{q\ge1}q^{-s}\sum_{n\in\Z} C_n\,\delta_{n/q}.
\]
Absolute convergence on compact sets follows from \(\norm{C_n}\ll_\eta
(1+|n|)^\eta\) with \(0<\eta<s-2\). Its normalized primitive is
\(\sum_{q\ge1}q^{-s}G(qx)\), where
\[
 G(t)=\begin{cases}
 \sum_{0<n\le t} C_n,&t\ge0,\\
 -\sum_{t<n\le0} C_n,&t<0.
 \end{cases}
\]
In particular \(G(0)=0\) and \(G(0)-G(0-)=C_0\).

Write \(\gamma\) for Euler's constant. Put
\begin{align*}
 J&=\begin{pmatrix}0&0&0\\0&-1&1\\0&0&-2\end{pmatrix},\\
 U(t)&=\big(t\log|t|+(2\gamma-3)t\big)J+(t/M)E_{12},
 \qquad U(0)=0,\qquad E(t)=G(t)-U(t).
\end{align*}
For \(s>1\) define
\begin{equation}\label{eq:defF}
 F_s(x)=\sum_{q\ge1}q^{-s}E(qx)
   +\fp_{v=s}\left[-\zeta'(v-1)xJ+\zeta(v-1)U(x)\right].
\end{equation}
Here \(\fp\) is the constant Laurent coefficient of the whole expression
in brackets. For \(s=2\) it equals \(\gamma_1 xJ+\gamma U(x)\) with
\(\zeta(1+w)=w^{-1}+\gamma-\gamma_1 w+O(w^2)\).
For \(s>2\), \(U(qx)=qU(x)+qx\log(q)J\) gives the primitive above.

\begin{theorem}\label{th:boundary}
For each real \(s>1\) the series in \eqref{eq:defF} converges locally
uniformly in increasing order of \(q\). The function \(F_s\) is
right-continuous with left limits. For every bounded interval \(I\) of
positive length and \(1\le p<\infty\),
\[
 V_p(F_s;I)<\infty
 \quad\Longleftrightarrow\quad V_p((F_s)_{33};I)<\infty
 \quad\Longleftrightarrow\quad ps>2.
\]
\end{theorem}

\begin{lemma}\label{lem:comp}
For \(X\ge1\),
\[
 V_1(E;[-X,X])\ll X\log(2X),\qquad
 \left\|\int_0^{\pm X} E(t)\dd t\right\|\ll X\log(2X).
\]
Consequently \(\norm{\sum_{q\le Q} E(qx)}\ll_H Q\log(2Q)\) for
\(|x|\le H\) and integers \(Q\ge1\).
\end{lemma}
\begin{proof}
The first estimate follows from \(\sum_{n\le X}\tau(n)
=\sum_{j\le X}\lfloor X/j\rfloor\ll X\log(2X)\) and direct integration
of \(\norm{U'}\). For the second set \(m=\lfloor\sqrt X\rfloor\).
Counting ordered pairs \(j\ell\le X\) with weight \(X-j\ell\) gives
\begin{align*}
 \sum_{n\le X}(X-n)\tau(n)
 &=2\sum_{j\le m}\sum_{\ell\le X/j}(X-j\ell)-m^2 X+
                    \left(\frac{m(m+1)}2\right)^2\\
 &= X^2 H_m-mX-m^2 X+\left(\frac{m(m+1)}2\right)^2+O(X),
\end{align*}
where \(H_m=\sum_{j\le m}1/j\). In the inner sum the remainder after
\(X^2/(2j)-X/2\) is \(j\{X/j\}(1-\{X/j\})/2\).
Inserting \(H_m=\log m+\gamma+1/(2m)+O(m^{-2})\) and
\(m=\sqrt X-\theta\), \(0\le\theta<1\), cancels the \(X^{3/2}\)
terms and leaves
\[
 \tfrac12 X^2\log X+(\gamma-\tfrac34)X^2+O(X)
 =\int_0^X\big(t\log t+(2\gamma-1)t\big)\dd t+O(X).
\]
Replacing \(\tau\) by \(\beta\) subtracts \(2\lfloor t\rfloor\) from
the summatory function and restores \(\one_{t\ge1}\), giving the
coefficient \(2\gamma-3\) in \(U\). Evenness gives the negative half-axis
up to values at integers, which do not affect the integral.
For a fixed integer shift the change in a partial sum comprises a fixed
endpoint correction and at most a fixed number of terms near the moving
endpoint. The integral of their absolute values is \(O(X\log(2X))\)
by the divisor sum estimate. The periodic entry of \(G\) differs from
\(t/M\) by \(O(1)\).

Finally compare the sum with \(x^{-1}\int_0^{Qx}E(t)\dd t\) for
\(x\ne0\). The error on each cell is bounded by its total variation.
For \(Q|x|\ge1\) the first two estimates apply, and for \(Q|x|<1\)
local boundedness suffices.
\end{proof}

By partial summation the series \(\sum q^{-v} E(qx)\) converges
uniformly on \(|x|\le H\) and compact subsets of \(\Re v>1\).
Indeed a dyadic block, including any initial segment, is
\(O_H((1+|v|)Q^{1-\Re v}\log(2Q))\).
This proves the convergence and one-sided limits in
Theorem~\ref{th:boundary}. The finite part term is continuous in \(x\).
Taking jumps termwise gives, for reduced \(r/d\) including \(0/1\),
\begin{equation}\label{eq:Fjump}
 \Delta F_s(r/d)=d^{-s}\sum_{k\ge1}k^{-s}C_{kr}.
\end{equation}
Each such sum converges absolutely by the subpower bound. All irrational
points are continuity points. For \(r\ne0\), the \(k=4\) term has
\(\beta(4r)\ge1\). For \(r=0\) the term \(\beta(8)>0\) suffices.
Every summand in the last diagonal entry has the same weak sign, so
\[
 -(\Delta F_s(r/d))_{33}\ge 4^{-s}d^{-s}.
\]
Equation \eqref{eq:count} proves divergence for \(ps\le2\) in that
entry and hence for the matrix.

\section{Reciprocity and the variation at the origin}\label{sec:recip}

For \(\ee\in\{-1,1\}\) use the two series
\[
 W_v^\ee(y)=\sum_{n\ge1} C_{\ee n} n^{-v}\psi(ny),\qquad
 \calD_\ee(v)=\sum_{n\ge1} C_{\ee n} n^{1-v}.
\]
The first converges normally in \(\Re v>1\), uniformly in \(y\).
The second, initially defined in \(\Re v>2\), continues meromorphically
to \(\Re v>1\), with at most a double pole at \(2\).
Indeed the periodic entry minus its mean has bounded partial sums,
and the mean gives \(\zeta(v-1)/M\). The unshifted divisor series is
\((\zeta(v-1)-1)^2\) by the ordered factorization interpretation.
For a shift \(\beta(n+c)\) reindex by \(j=n+c\). For large \(j\),
\((j-c)^{1-v}-j^{1-v}=O_{c,v}(j^{-\Re v})\) locally uniformly in
\(v\). The difference series converges normally, and the remaining
finite corrections are entire. Evenness handles both signs.

\begin{proposition}\label{prop:reciprocal}
For \(s>1\) and \(u>0\),
\begin{align}
 F_s(\ee u)
 &=\frac{\ee-1}{2}\zeta(s)C_0
   +\ee \fp_{v=s}\left[\frac{u^{v-1}}{v-1}\calD_\ee(v)\right]\notag\\
 &\quad+u^s W_s^\ee(-\ee/u)
    -s\int_0^u t^{s-1} W_s^\ee(-\ee/t)\dd t .
 \label{eq:recip}
\end{align}
\end{proposition}
\begin{proof}
For \(y>0\) let \(T_+(y)=\sum_{q\ge y}q^{-v}\) and
\(T_-(y)=\sum_{q>y}q^{-v}\), with positive integral indices.
For \(\Re v>1\) both identities are expressed by
\[
 T_\ee(y)=\frac{y^{1-v}}{v-1}+
   \ee y^{-v}\psi(-\ee y)
   -\ee v\int_y^\infty \psi(-\ee t)t^{-v-1}\dd t.
\]
The right side has derivative zero between integers, drops by \(m^{-v}\)
at \(m\in\N\), and tends to zero at infinity. Its value at the jump
is the left limit for \(+\) and the right limit for \(-\).

When \(\Re v>2\), absolute convergence permits the rearrangement
\[
 \sum_{q\ge1}q^{-v}G(\ee qu)
   =\frac{\ee-1}{2}\zeta(v)C_0+
      \ee\sum_{n\ge1}C_{\ee n}T_\ee(n/u).
\]
The strict inequality for \(T_-\) follows from the open lower end in
the negative branch of \(G\). Substituting the two tail formulas and
changing variables \(t=n/w\) in the tail integrals gives
\eqref{eq:recip} at parameter \(v\) before taking finite parts.
The integral after substitution is bounded absolutely using
\(\sum \norm{C_{\ee n}}n^{-\Re v}<\infty\) and
\(\int_0^u w^{\Re v-1}\dd w<\infty\).
Both sides now continue meromorphically to \(\Re v>1\), the left by
\eqref{eq:defF} and Lemma~\ref{lem:comp}, the right by the preceding
series estimates. Equality of constant Laurent coefficients proves
the formula for every indicated \(s\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:boundary}]
Suppose \(ps>2\). By Theorem~\ref{th:main} both \(W_s^\ee\) have
bounded \(p\)-variation on every period. The integral in
\eqref{eq:recip} is absolutely continuous down to \(u=0\).
The finite part in the same formula is a linear combination of
\(u^{s-1}(\log u)^j\) with \(0\le j\le2\), whose derivatives are
integrable at zero.

For the remaining product use
\[
 V_p(fg;I)\le \norm{f}_{\infty,I} V_p(g;I)
             +\norm{g}_{\infty,I} V_p(f;I)
\]
for a scalar \(f\) and a matrix \(g\). On
\(I_j=[1/(j+1),1/j]\), \(j\ge1\), the map \(u\mapsto-\ee/u\)
traverses exactly one period monotonically. Reversing a partition
preserves its variation sum. Thus
\[
 V_p\big(u^s W_s^\ee(-\ee/u);I_j\big)
 \le j^{-s}\big(V_p(W_s^\ee;[0,1])+\norm{W_s^\ee}_\infty\big).
\]
These bounds are summable. Concatenation and passage to the limit at
zero give finite variation on \([0,1]\) for this product extended by
zero. On compact intervals away from zero there are only finitely many
periods. The left limit of \(F_s\) at zero is \(-\zeta(s)C_0\), and
the right value is zero. Adding this single jump completes the bound.
\end{proof}

In the range \(1<s\le2\), the last diagonal entry has infinite total
variation on every nondegenerate interval. Its distributional derivative
therefore fails to be a locally finite measure there. Formula
\eqref{eq:defF} still fixes an ordinary right-continuous primitive,
and \eqref{eq:Fjump} retains the individual rational jumps.

\newpage
\section*{Author contributions, AI assistance and review}
Rui Hao directed the study of how the residues of meromorphic functions encoding integer factorizations govern the variation of sums with jumps at rational points.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, checks, organization and preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}